\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,array,graphicx}
\usepackage{float}
\usepackage[letterpaper,left=1.01in,right=1.01in,top=0.90in,bottom=0.90in]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={All low-order marginals of a noisy quantum shift from one shallow circuit mixture},pdfauthor={Mark Gladden}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\id}{\mathrm{id}}
\newcommand{\HH}{\mathcal H}
\newcommand{\D}{\mathcal D}
\newcommand{\R}{\mathcal R}
\newcommand{\Q}{\mathcal Q}
\newcommand{\V}{\mathcal V}
\newcommand{\M}{\mathcal M}
\newcommand{\U}{\mathcal U}
\newcommand{\cL}{\mathcal L}
\newcommand{\cS}{\mathcal S}
\newcommand{\dm}{\diamond}

\newcommand{\pt}[1]{\Tr_{#1^c}}
\newcommand{\data}{\mathfrak D}
\title{\bfseries All low-order marginals of a noisy quantum shift\\from one shallow circuit mixture}
\author{Mark Gladden\\[-1pt]\small EQP AI}
\date{}
\pdftrailerid{}
\begin{document}
\maketitle
\begin{abstract}
On a ring of qudits, consider translation by one site followed by independent depolarization with retained fraction \(0<p\leq 1/2\). For every \(k\geq 1\) and every ring tiled by at least two blocks of \(k+1\) sites, we construct one finite distribution over system-only nearest-neighbor unitary circuits whose averaged channel agrees with the noisy translation on every set of at most \(k\) output sites. The input is the entire ring and may be entangled with a reference. Each circuit uses at most \(2k\) disjoint SWAP rounds and one onsite round, at integrated per-site generator strength at most \(2\pi(k+1-1/d)\) in local dimension \(d\). The mask selecting which outputs receive their predecessors has product marginals of order \(k\) but forbids long runs. On one complete construction block the discrepancy is exactly \([2p(1-d^{-2})]^{k+1}\) in full diamond norm. Thus no affine test of the combined low-order output channels separates the noisy shift from every allowed deterministic circuit at this budget. This is a convex-hull statement, not a deterministic or global simulation.
\end{abstract}

\section{The test and its quantifiers}
A shift moves the contents of every site one step in the same direction. Reversible quantum cellular automata on a line distinguish the shift from finite-depth circuits by an index \cite{GNVW}. What can an observer conclude if the arriving qudit is independently replaced by the maximally mixed state with probability \(1-p\)? The observer in this paper may prepare any input, retain a reference, and reconstruct each reduced channel on up to \(k\) outputs, including disconnected sets. Even an arbitrarily accurate linear combination of these data has a limitation. A single probability law on shallow circuits, fixed without knowing the input or output region, reproduces this entire tuple after averaging. An individual draw is not claimed to do so.

Here is the simplest nontrivial example. In a six-qubit ring take \(p=1/2\) and group the outputs into two consecutive triples. On each triple choose uniformly between the binary strings \(000,011,101,110\). A one directs the predecessor's wire to that output; no state is copied. A zero serves as a break in the routing and is twirled at the end. Every pair of bits has precisely the law of two independent fair coins, but an entire triple never retains all three wires. Thus the construction can agree on every pair while differing on a triple. We will calculate that difference as \(27/64\) in diamond norm.

Our question concerns noisy channel data, not an extension of the reversible index. Information currents in nonunitary automata, including constructions built from swaps and dissipative operations, were studied in \cite{Wagner}. Mixing dynamical families can destroy CP-divisibility \cite{Jagadish}. Our separate endpoint argument below uses only the noninvertibility of the averaged map. Shared randomness can also change the classical distributions generated by shallow circuits with a fixed input and readout \cite{shared}. Here the objects matched are channels, for arbitrary inputs. With the same type of independent target noise on qubits, Ref.~\cite{Fixed} lower-bounds the \emph{global} error of one fixed unitary circuit followed by input-independent correlated Pauli noise. Its witness may depend on the circuit. Ref.~\cite{Marginal} instead certifies a single three-input, two-output dephased channel using 72 product preparation/readout configurations; on a larger system it fixes the exterior input. Here a common mixing law gives \emph{exact reduced maps on the full input algebra}; the target has independent onsite depolarization, not correlated dephasing.

Section~\ref{sec:model} specifies the resource bound. Section~\ref{sec:construct} constructs and compiles a classical mask and proves the simultaneous channel identity. Section~\ref{sec:gap} computes the first full-block discrepancy. Section~\ref{sec:testing} separates the affine conclusion from two simpler facts about short times and single regions.

\section{Channels, resources and main statement}\label{sec:model}
Let \(\Lambda=\mathbb Z/N\mathbb Z\), \(\HH=(\mathbb C^d)^{\otimes N}\), and let \(\cS_N\) denote the unitary right-shift channel, so output \(j\) receives input \(j-1\). On one site write
\begin{equation}
 \R(A)=\Tr(A)I/d,\qquad \Q=\id-\R,\qquad
 \D_p=\R+p\Q,\qquad \V_{p,N}=\D_p^{\otimes N}\circ\cS_N .
 \label{eq:target}
\end{equation}
We measure the distance between channels by the full diamond norm, without a factor \(1/2\). It is the supremum of the induced trace norm after adjoining an identity map on an inert reference. A partial trace \(\pt Y\) removes all outputs outside \(Y\), never the input or a reference.

For comparison consider a deterministic propagator \(\mathcal E(t)\) on \(\HH\) obeying
\begin{equation}
 \dot{\mathcal E}(t)=\cL(t)\circ\mathcal E(t),\qquad \mathcal E(0)=\id,\qquad
 \cL(t)=\sum_Z\cL_Z(t),\qquad
 \sup_{t,j}\sum_{Z\ni j}\|\cL_Z(t)\|_\dm\leq J .
 \label{eq:budget}
\end{equation}
Each term separately generates trace-preserving Gorini--Kossakowski--Lindblad--Sudarshan (GKLS) dynamics and is supported on an interval of at most \(r\) sites, where \(r\geq2\); the coefficients may be piecewise continuous. No retained auxiliary system may couple to the ring. We write \(\theta=JT\) for the available per-site action and take \(\hbar=1\). Our circuits use only Hamiltonian terms on single sites or bonds. Randomization means a classical draw among entire deterministic schedules, not feedback, postselection, or a quantum environment carried along the ring.

\begin{theorem}[Simultaneous matching]\label{thm:main}
Let \(k\geq1\), \(L=k+1\), \(N\in L\mathbb N\) with \(N\geq2L\), \(d\geq2\), and \(0<p\leq1/2\). There is a finite ensemble of unitary channels \((\lambda_\omega,\U_\omega)\) such that each circuit has at most \(2k\) disjoint nearest-neighbor SWAP rounds and one round of onsite unitaries. Each lies within the budget
\begin{equation}
 \theta_k(d)=2\pi(k+1-1/d).
 \label{eq:cost}
\end{equation}
The averaged channel \(\M=\sum_\omega\lambda_\omega\U_\omega\) satisfies
\begin{equation}
 \pt Y\circ \M=\pt Y\circ\V_{p,N}
 \qquad \text{for every }Y\subseteq\Lambda,\quad |Y|\leq k.
 \label{eq:matches}
\end{equation}
Both sides are maps on the entire ring, and equality holds after adjoining any finite reference. The ensemble is independent of \(Y\) and of the input.
\end{theorem}

No translation invariance of the circuit distribution is required. We fix a partition into \(L\)-site blocks; the more precise agreement criterion will depend on this partition. The number of branches can grow with the circumference, while the depth and action bound do not.

\section{From matching moments to matching channels}\label{sec:construct}
Imagine first choosing a Bernoulli mask for the shift in \eqref{eq:target}. Each output marked one must receive its predecessor. After the other outputs have been reset, no observer can tell which discarded wire reached which reset site. Thus it suffices to route the marked runs; their length, rather than the number of runs, controls the parallel depth. Independent marks would allow arbitrarily long runs. Benjamini, Gurel-Gurevich and Peled \cite[Prop.~26]{BGP} give the exact mask used here: on \(k+1\) sites the fair parity class excluding all ones, with its ones independently retained at rate \(2p\), has the law in \eqref{eq:mask}. Natarajan, Ramachandra and Tan \cite[Theorem~9]{NRT} give its general one-parameter form. Our contribution is to compile these masks into one bounded circuit mixture for the prescribed noisy shift, not to construct a new probability law.

\begin{lemma}[Mask with a break in every block]\label{lem:mask}
On each fixed block of \(L\) consecutive sites, use the following specialization of \cite[Theorem~9]{NRT}:
\begin{equation}
 \pi(z)=p^{|z|}(1-p)^{L-|z|}-(-1)^{L-|z|}p^L,
 \qquad z\in\{0,1\}^L ,
 \label{eq:mask}
\end{equation}
where \(|z|\) counts ones. Sampling \(\pi\) independently across blocks gives a probability law whose restriction to every set of at most \(k\) sites is product Bernoulli\((p)\). Almost surely every run of consecutive ones in the periodic ring has length at most \(2k\).
\end{lemma}
\begin{proof}
In the parametrization of \cite[Theorem~9]{NRT}, the probability of an atom with one-set \(J\) is its product probability plus \((-1)^{|J|}s\). Set \(n=L\), all marginals \(a_j=p\), and \(s=(-1)^{L+1}p^L\); this gives \eqref{eq:mask} and cancels the all-one atom. Summing the correction over either value of one free bit gives zero. This proves normalization and all proper block marginal identities. Wherever a term is subtracted, the product mass is at least \(p^L\), since \(1-p\geq p\); elsewhere a nonnegative term is added. The all-one vector has probability zero. A set of at most \(L-1\) sites intersects every block properly, so block independence gives its asserted joint law. No run can traverse a full block. It can occupy a suffix of one block and a prefix of the next, with at most \(L-1\) sites in each, including across the periodic boundary.
\end{proof}

The block law itself is known. Ref.~\cite{bits} treats the different problem of maximizing the all-ones probability; here its vanishing makes bounded-depth routing possible (Figure~\ref{fig:routing}). When \(p>1/2\) a vector with precisely two zeros has weight \(p^{L-2}(1-2p)<0\). This rules out \eqref{eq:mask} in that range, not all possible constructions.

Routing specified wires while leaving the rest unspecified is partial routing via matchings \cite[Def.~1]{CSU}; the adjacent-SWAP decomposition of an interval cycle is standard \cite[Eq.~(A1)]{OBG}. Brambilla, Tosini and Perinotti \cite[\S II.2, Eq.~(5)]{BTP} implement a restricted quantum cellular automaton by a neighborhood unitary, undetermined on the complementary algebra. Werner's unitary-depolarizer identity \cite[Eqs.~(5)--(6)]{Werner} supplies the onsite Weyl average. Here the reset outputs absorb the freedom in each route, so the same distribution works for all observed regions.

\begin{lemma}[Physical realization for a given mask]\label{lem:routing}
Fix a mask in the support of Lemma~\ref{lem:mask}, and put \(E_1=\id\), \(E_0=\R\). There is a fixed permutation circuit of depth at most \(2k\) followed by random onsite unitaries, each realization within \eqref{eq:cost}, such that the channel averaged over the onsite choices is
\begin{equation}
  \mathcal E_z=\left(\bigotimes_{j\in\Lambda}E_{z_j}\right)\circ\cS_N .
  \label{eq:conditional}
\end{equation}
\end{lemma}
\begin{proof}
Each zero at \(a\), together with the immediately following \(\ell\) ones, defines a segment \(a,\ldots,a+\ell\) in cyclic order. These segments partition the ring, including singleton segments. On a nontrivial segment apply the swaps
\[
  (a+\ell-1,a+\ell),\ (a+\ell-2,a+\ell-1),\ \ldots,\ (a,a+1)
\]
in the order displayed. The last input of this segment arrives at its zero site \(a\); every other input is shifted one position right. For instance labels \((A,B,C)\) on a zero followed by two ones become \((A,C,B)\) and then \((C,A,B)\). Swaps on different segments have disjoint support, so the required number of parallel rounds is the maximum \(\ell\), at most \(2k\).

At each zero output draw a Weyl unitary \(X^uZ^v\) uniformly and independently, where \(X|s\rangle=|s+1\bmod d\rangle\) and \(Z|s\rangle=e^{2\pi i s/d}|s\rangle\). Averaging over \(v\) kills off-diagonal matrix units; averaging over \(u\) sends every surviving diagonal unit to \(I/d\). The twirl therefore realizes \(\R\), as a linear map also when tensored with identities on other systems. The output permutation of the routing circuit and that of \(\cS_N\) agree on the source label of every marked output. Their difference is just a permutation among unmarked outputs. Resetting those outputs traces out those same remaining input factors and supplies a maximally mixed state on each; this is invariant under their permutation. This gives \eqref{eq:conditional} without any separability assumption.

Finally a SWAP \(P\) is implemented up to a scalar phase by \(e^{-i\pi P/2}\). For the unit-duration generator \(-i[H,\cdot]\), the diamond norm is at most \(2\|H\|_\infty\), by the trace ideal inequalities also on system plus reference. Thus a SWAP round costs at most \(\pi\) per site. An onsite unitary has at most \(d\) eigenphases; a gap of at least \(2\pi/d\) allows the remaining arc to be centered so that a Hermitian logarithm has norm at most \(\pi(1-1/d)\), up to phase. Its round costs at most \(2\pi(1-1/d)\). For any \(J>0\) take time \(\pi/J\) per SWAP round and \(2\pi(1-1/d)/J\) for the onsite gates. At most one term acts at each site in a round. Padding with zero generators gives a common end time and proves \eqref{eq:cost}.
\end{proof}

\begin{figure}[H]
\centering
\includegraphics[width=\linewidth]{figures/routing.pdf}
\caption{One draw of the shared schedule for \(N=6\), \(k=2\), \(p=1/2\). The supported mask \(011\mid110\) produces a run of four ones across the block boundary. Reading the SWAP rounds from left to right sends each marked output its predecessor. At each zero, a separate random Weyl acts on the routed wire; replacement by \(I/d\) occurs only after averaging.}
\label{fig:routing}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Sample the masks and then the Weyl gates of Lemma~\ref{lem:routing}. Both choices range over finite sets. In \(\pt Y\circ\mathcal E_z\) all factors outside \(Y\) can be removed before the partial trace because \(E_0,E_1\) preserve trace. Only the marginal law of the bits on \(Y\) remains. By Lemma~\ref{lem:mask} it is product for \(|Y|\leq k\), including disconnected \(Y\). The mean map on these outputs is therefore \(\D_p^{\otimes |Y|}\); composing with \(\pt Y\circ\cS_N\) gives \eqref{eq:matches}. The proof used identities of linear maps rather than of probabilities for selected input states; tensoring the identities with a reference leaves them valid.
\end{proof}

\section{What first changes on a full block}\label{sec:gap}
Since the twirled branches have the same shift on the input side, they can be averaged one block at a time. Expanding the two terms in \eqref{eq:mask} gives
\begin{equation}
 \M=\left(\bigotimes_B\Phi_{L,p}\right)\circ\cS_N,
 \qquad
 \Phi_{L,p}=\D_p^{\otimes L}-p^L\Q^{\otimes L}.
 \label{eq:block}
\end{equation}
The sign for each zero in the expansion of \((\id-\R)^{\otimes L}\) is exactly the sign in the mask correction. Positivity of the channel in \eqref{eq:block} follows from the explicit circuit mixture, not from subtracting maps. Since \(\Tr\circ\Q=0\), a partial trace over even one output of a block removes its entire correction. Hence \eqref{eq:matches} in fact holds for any output set containing no complete partition block, regardless of cardinality.

Piroli and Cirac \cite[Example~2, Eq.~(9)]{PC} already exhibit a Choi correction invisible after tracing any one site, there relative to complete depolarization. For the defect of this particular mixture, the norm calculation below is an instance of Sacchi's discrimination formula for mixtures of a common orthogonal unitary basis \cite[Eqs.~(17)--(19)]{Sacchi}.

\begin{proposition}[Distance on one complete block]\label{prop:distance}
For each block \(B\) of the chosen partition,
\begin{equation}
 \bigl\|\pt B\circ\M-\pt B\circ\V_{p,N}\bigr\|_\dm
 =\bigl[2p(1-d^{-2})\bigr]^L .
 \label{eq:diamond}
\end{equation}
\end{proposition}
\begin{proof}
After the input shift the difference on \(B\) is \(-p^L\Q^{\otimes L}\) applied to the reduced block input. Precomposition with the shift and the partial trace cannot increase the diamond norm. Conversely, a state on the predecessor inputs and their references can be extended by a product state on the discarded inputs, so this reduction loses no attainable norm. Averaging over the \(d^2\) Weyl conjugations gives \(\R\). Consequently \(\Q\) is a signed sum of unitary channels with coefficient \(1-d^{-2}\) on the identity and \(-d^{-2}\) on the other \(d^2-1\) terms. The sum of absolute coefficients is \(a_d=2(1-d^{-2})\). The tensor-product expansion gives \(\|\Q^{\otimes L}\|_\dm\leq a_d^L\).

For a matching lower bound put a normalized maximally entangled pair \(\Omega\) on each predecessor input of \(B\) and a separate reference qudit. Applying \(\Q\) to one half of one pair gives \(|\Omega\rangle\langle\Omega|-I/d^2\), whose eigenvalues are \(1-d^{-2}\) once and \(-d^{-2}\) with multiplicity \(d^2-1\). The resulting product operator has trace norm \(a_d^L\). Multiplication by \(p^L\) proves the formula. In particular we did not presume that a normalized Choi test input is optimal for every channel difference.
\end{proof}

Figure~\ref{fig:diagnostic} contrasts partial and complete blocks. The discrepancy is strictly positive for \(p>0\). On the example \(d=2,k=2,p=1/2\), the full-block value is \((3/4)^3=27/64\). One need not use the optimal reference-assisted experiment simply to see a difference. With the three preceding wires prepared in \(|0\rangle\), the expectation of \(Z\otimes Z\otimes Z\) on the block is \(1/8\) for the target and zero for the construction. This observable distinguishes this particular mixture; it does not separate the target from the entire allowed class.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/diagnostic.pdf}
\caption{Exact distances for three choices of observed outputs on a six-qubit ring with two blocks of length three. Even observing four outputs gives zero discrepancy when neither block is complete (middle row). On one complete block, the full diamond norm is \((3p/2)^3\) for \(0<p\leq 1/2\) (bottom row and curve); this is not a claim about every three-site subset.}
\label{fig:diagnostic}
\end{figure}

The difference between a mixture and a deterministic endpoint is also visible algebraically. For any \(L\)-fold tensor of nonzero traceless operators, \(\D_p^{\otimes L}\) and \(p^L\Q^{\otimes L}\) agree. Thus \(\Phi_{L,p}\) has a nontrivial kernel, and so does \(\M\). By contrast, a finite-dimensional linear evolution with bounded piecewise-continuous generator has an invertible fundamental solution at any finite time (its inverse need not be positive). Therefore this \(\M\) is not the endpoint of a single such GKLS evolution.

\section{Consequences for testing}\label{sec:testing}
Write \(\data_k(\mathcal E)=(\pt Y\circ\mathcal E: |Y|\leq k)\) for the complete tuple of low-order data, all referring to one endpoint. Any affine function of this tuple can use preparations, observables and coefficients that differ across regions. It can probe a disconnected region or include reference systems.

\begin{corollary}\label{cor:witness}
Suppose all deterministic evolutions of \eqref{eq:budget} at action \(\theta\geq\theta_k(d)\) satisfy \(F(\data_k(\mathcal E))\leq b\), for a real affine functional \(F\). Then \(F(\data_k(\V_{p,N}))\leq b\).
\end{corollary}
\begin{proof}
Linearity of marginalization gives \(\data_k(\V_{p,N})=\sum_\omega\lambda_\omega\data_k(\U_\omega)\). Apply the affine functional and use the deterministic bound for each term.
\end{proof}
This argument does not produce a deterministic circuit that matches all the reduced channels at once. Nor does it bound a nonlinear statistic of many measured marginals, a multi-copy test of a fixed unknown circuit, or measurements interleaved with the dynamics. For two trials, holding the branch fixed gives \(\sum_\omega \lambda_\omega\U_\omega^{\otimes 2}\), whereas drawing afresh gives \(\M^{\otimes 2}\); the one-use argument does not identify these channels. The theorem also presumes freedom to choose a classical schedule in advance; it is a statement about local quantum dynamics in each branch, not about the resources of a classical random controller.

\paragraph{Short-action contrast.}
Choose a one-site Hermitian \(B\) of operator norm one with eigenvalues \(+1\) and \(-1\), acting on output \(j\). The remaining eigenvalues can be set to zero, so \(\Tr B=0\). In the adjoint equation
\(\tfrac{d}{dt}\mathcal E(t)^*B=\mathcal E(t)^*\cL(t)^*B\),
terms disjoint from \(j\) annihilate \(B\), since their adjoints annihilate the identity. Unital completely positive maps contract the operator norm on Hermitian operators. For the remaining terms, trace-norm duality gives \(\|\cL_Z^*B\|_\infty\leq\|\cL_Z\|_\dm\|B\|_\infty\). Integration and the per-site bound give \(\|\mathcal E(T)^*B-B\|_\infty\leq JT=\theta\). Prepare \(j\) in a \(+1\) eigenstate and \(j-1\) independently in a \(-1\) eigenstate. The target gives expectation \(-p\) on \(B\), while the comparator gives at least \(1-\theta\). In particular
\[
 \|\pt{\{j\}}\circ\mathcal E-\pt{\{j\}}\circ\V_{p,N}\|_\dm
 \geq \max\{0,1+p-\theta\}.
\]
This elementary bound can distinguish all comparators at small action. The sufficient action in Theorem~\ref{thm:main} is not asserted to be the threshold between distinguishability and indistinguishability.

\paragraph{One chosen region.}
For comparison, if a proper region \(Y\) of size \(s\geq1\) is specified \emph{before} the simulation, take its indicator mask as a deterministic choice. The same disjoint segment rotations need at most \(s\) rounds. Follow them with \(\D_p\) on \(Y\), now using a deterministic parallel GKLS evolution: \(\D_p=\exp[\log(1/p)(\R-\id)]\). This identity follows from \(\R^2=\R\), and \(\R-\id\) is a GKLS generator, for instance by its representation as an average of unitary conjugations minus the identity. Its diamond norm is \(a_d\) by the single-site calculation in Proposition~\ref{prop:distance}. Every selected output receives its correct predecessor with the correct depolarization. An action of \(\pi s+a_d\log(1/p)\) suffices for this single region, even for \(0<p\leq1\). The same deterministic evolution need not work for a different \(Y\). Preparing the schedule without knowing which outputs will be measured is the additional requirement in \eqref{eq:matches}.

\paragraph{Finite checks.}
In the editable source supplement, run \texttt{sh replay.sh} from the root. It runs \path{controls/check_masks_and_routing.py} and \path{controls/check_quantum_channels.py} in a new directory and reports the paths of both result files. Exact parameter grids, seeds, tolerances and reference outputs are in \path{REBUILD.md}. The scripts enumerate 18 exact rational mask cases, 5,213 two-block routing masks and 1,002 chosen-region masks. They test reversal of the SWAP order, exclusion of the all-one mask, and the loss of positivity above \(p=1/2\). Four dense tests with reference qubits cover 54 low-order regions, counting the empty region in each test; the maximum reduced-state Frobenius residual is below \(3.3\times10^{-16}\). Ten exact cases in dimensions two and three check the normalized Choi spectrum of \(\Phi_{L,p}\) and the block discrepancy. These controls test formulas on finite instances; the general bounds follow from the preceding arguments, not from an optimization or a numerical extrapolation.

\section*{AI disclosure}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}